\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,tikz}
\usepackage[hidelinks,unicode]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\tikzset{
  vtx/.style={circle,fill=black,inner sep=1.25pt},
  lab/.style={fill=none,inner sep=1pt},
  ge/.style={line width=.55pt}
}

\DeclareMathOperator{\ex}{ex}
\newcommand{\F}{\mathcal F}
\newcommand{\W}{\mathcal W}
\newcommand{\C}{\mathcal C}
\newcommand{\Og}{\mathcal O_g}
\newcommand{\fq}{\mathfrak C}
\hypersetup{pdftitle={Short odd cycles and bipartite extremal numbers of linear growth},pdfauthor={Xidan Song},pdfsubject={Extremal graph theory},pdfkeywords={odd girth, bipartite extremal number, Turan number}}
\title{\bfseries Short odd cycles and bipartite extremal numbers of linear growth}
\author{Xidan Song\\[2pt]
{\small School of Computer Science, Wuhan University}\\[-1pt]
{\small\href{mailto:liuqingdamafen@whu.edu.cn}{\texttt{liuqingdamafen@whu.edu.cn}}%
\quad\href{https://orcid.org/0000-0003-2612-6296}{ORCID 0000-0003-2612-6296}}}
\date{}
\begin{document}
\maketitle
\begin{abstract}

Let $\mathcal F$ be a finite family of bipartite graphs. Write $z_{\mathcal F}(n)$ for its bipartite extremal number on $n$ vertices, and let $\Delta_{\mathcal F}(n,g)$ be the excess over $z_{\mathcal F}(n)$ when the host graph is required to avoid $\mathcal F$ and all odd cycles of length at most $g$. If $z_{\mathcal F}(n)$ grows linearly, we prove that $\limsup_{n\to\infty}\Delta_{\mathcal F}(n,g)/n=O_{\mathcal F}(1/g)$ for odd $g\ge3$, allowing disconnected forbidden graphs. For the four-graph counterexample of Wang and Zhao to the Erd\H{o}s--Simonovits conjecture, we prove the uniform estimate $\Delta_{\mathcal W}(n,g)=n/(2g)+O(n/g^2+1)$ for odd $g\ge7$. In particular, the excess is asymptotic to $n/(2g)$ whenever $g\to\infty$ and $g=o(n)$. For every fixed $g\ge7$ congruent to $3$ modulo $4$, the excess is $n/[2(g+1)]+O(1)$.

\end{abstract}



\section{Introduction}
All graphs are finite and simple, and containment means containment as an ordinary subgraph. Write $v(G)$ and $e(G)$ for the order and size of $G$. For a finite family $\F$ of bipartite graphs, let $z_{\F}(n)$ be the largest number of edges in an $\F$-free bipartite graph on $n$ vertices in total. The two parts may have different sizes. Write $\ex(n,\mathcal L)$ for the corresponding extremal number with no restriction on the host. For odd $g\ge3$ put
\[
\Og=\{C_3,C_5,\ldots,C_g\},\qquad
\Delta_{\F}(n,g)=\ex(n,\F\cup\Og)-z_{\F}(n).
\]
The gap is nonnegative. It measures the advantage, in edges, of allowing odd cycles longer than $g$.

Erd\H{o}s and Simonovits \cite[Conjecture 3]{ES} asked whether, for every finite forbidden family, some fixed cutoff yields asymptotic equality with the bipartite extremal number. See also the survey of F\"uredi and Simonovits \cite{FS}. For certain families of even cycles, Keevash, Sudakov and Verstra\"ete \cite{KSV} showed that forbidding a single sufficiently long odd cycle suffices. Results for smooth bipartite families and related minimum-degree conditions were obtained in \cite{AKSV,JLM}. These results concern superlinear extremal numbers.

At linear growth, Wang and Zhao \cite{WZ} disproved the conjecture with the family
\[
\W=\{A_4,A_6,D,S\sqcup T\}.
\]
Here $A_i$ is a cycle of length $i$ with three leaves attached to the same vertex, $S=K_{1,5}$, and $T$ consists of three paths of length five meeting only at their common endpoint. To form $D$, join the midpoint of a ten-edge path to the centre of a disjoint $K_{1,4}$ by one edge. Figure~\ref{fig:family} shows the four graphs.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,ge]
\begin{scope}[shift={(0,0)}]
  \foreach \i in {1,...,4} {\coordinate (p\i) at ({90*(\i-1)}:0.78);}
  \draw (p1)--(p2)--(p3)--(p4)--cycle;
  \foreach \i in {1,...,4} {\node[vtx] at (p\i) {};}
  \foreach \a in {55,90,125} {\draw (p1)--++(\a:0.62) node[vtx] {};}
  \node[lab] at (0.15,-1.18) {$A_4$};
\end{scope}
\begin{scope}[shift={(4.4,0)}]
  \foreach \i in {1,...,6} {\coordinate (q\i) at ({60*(\i-1)}:0.78);}
  \draw (q1)--(q2)--(q3)--(q4)--(q5)--(q6)--cycle;
  \foreach \i in {1,...,6} {\node[vtx] at (q\i) {};}
  \foreach \a in {55,90,125} {\draw (q1)--++(\a:0.62) node[vtx] {};}
  \node[lab] at (0.15,-1.18) {$A_6$};
\end{scope}
\begin{scope}[shift={(0.2,-2.85)}]
  \foreach \i in {0,...,10} {\node[vtx] (d\i) at ({0.33*(\i-5)},0) {};}
  \foreach \i [evaluate=\i as \j using int(\i+1)] in {0,...,9} {\draw (d\i)--(d\j);}
  \node[vtx] (dc) at (0,0.6) {};
  \draw (d5)--(dc);
  \foreach \a in {20,67,113,160} {\draw (dc)--++(\a:0.55) node[vtx] {};}
  \node[lab] at (0,-0.5) {$D$};
\end{scope}
\begin{scope}[shift={(5.1,-2.85)}]
  \node[vtx] (s0) at (-1.25,0) {};
  \foreach \a in {0,72,144,216,288} {\draw (s0)--++(\a:0.46) node[vtx] {};}
  \node[vtx] (t0) at (0.55,0) {};
  \foreach \a in {0,125,235} {
    \draw (t0)--++(\a:1.05);
    \foreach \i in {1,...,5} {\path (t0) ++(\a:{0.21*\i}) node[vtx] {};}
  }
  \node[lab] at (-0.35,-1.0) {$S\sqcup T$};
\end{scope}
\end{tikzpicture}
\caption{The four forbidden graphs, redrawn from Wang and Zhao \cite[Fig.~1]{WZ}. Their orders are $7,9,16,22$, respectively.}
\label{fig:family}
\end{figure}
Wang and Zhao proved that $z_{\W}(n)=2n+O(1)$. For every fixed odd $g\ge3$, their construction gives
\[
\Delta_{\W}(n,g)\ge \frac{n}{8\lceil g/4\rceil}-O_g(1).
\]
They also established asymptotic equality at a fixed cutoff when every forbidden graph is connected and $z_{\F}(n)=\Theta(n)$ \cite[Proposition 1.3]{WZ}. We determine how the worst possible gap per vertex decays with $g$ when the family may have disconnected members. For the particular family $\W$ we determine the leading term when $g$ grows with $n$.

\begin{theorem}\label{thm:A}
Let $\F$ be a nonempty finite family of bipartite graphs, each with at least one edge, and suppose $z_{\F}(n)=\Theta(n)$. There is a constant $C_{\F}$ such that for every odd $g\ge3$,
\[
D_{\F}(g):=\limsup_{n\to\infty}\frac{\Delta_{\F}(n,g)}{n}\le \frac{C_{\F}}{g}.
\]
\end{theorem}
\begin{corollary}\label{cor:ratio}
Under the hypotheses of Theorem~\ref{thm:A}, for every sequence of odd integers $g(n)\to\infty$,
\[
\ex(n,\F\cup\mathcal O_{g(n)})=(1+o(1))z_{\F}(n).
\]
\end{corollary}
At finite order the general estimate has an additional term $\rho_{\F}(n)=o_{\F}(n)$ independent of $g$; see Lemma~\ref{lem:finite}. For the Wang--Zhao family one can obtain bounds with absolute additive constants.

\begin{theorem}\label{thm:B}
For all $n\ge1$ and odd $g\ge7$,
\[
\frac{n}{8\lceil g/4\rceil}-87\le \Delta_{\W}(n,g)
\le\max\left\{82,\frac{n-1}{2(g+1)}\right\}.
\]
In particular, uniformly in this range,
\[
\Delta_{\W}(n,g)=\frac{n}{2g}+O\!\left(\frac{n}{g^2}+1\right).
\]
\end{theorem}
\begin{corollary}\label{cor:optimal}
If $g=g(n)$ is odd, $g\to\infty$ and $g=o(n)$, then $\Delta_{\W}(n,g)\sim n/(2g)$. Moreover,
\[
\lim_{\substack{g\to\infty\\g\ {\rm odd}}}gD_{\W}(g)=\frac12.
\]
For every fixed $g\ge7$ with $g\equiv3\pmod4$,
$\Delta_{\W}(n,g)=n/[2(g+1)]+O(1)$.
\end{corollary}
In particular the order $1/g$ in Theorem~\ref{thm:A} is sharp over finite families with linear bipartite extremal number.

Two arguments account for the different conclusions. In the general case, a bounded set of vertices meets every copy of each forbidden component type that occurs too infrequently for a greedy packing. Such a set can meet a linear number of edges. We cut out bipartite balls around it, paying only for the boundaries, and replace the rest by a bipartite graph. When the pieces are put back together, abundant component types can be embedded greedily in the original graph. This last step prevents a disconnected forbidden graph from appearing across the pieces. For $\W$, a component separated from a high-degree vertex can contribute at most one edge above the baseline of two per vertex. We show that every component making this contribution uses at least $2(g+1)$ vertices. This accounts for the coefficient $1/2$.

\section{The bound for arbitrary families}\label{sec:finite}

Let $\F$ be a nonempty finite family of bipartite graphs, each with at least one edge. Write $h_0=\max_{F\in\F}v(F)$ and delete all isolated vertices from the members of $\F$. In any host of order at least $h_0$, a copy of a reduced member can be extended to a copy of the original member by choosing unused vertices. Thus the reduction preserves avoidance at every such order. For the reduced family, still denoted by $\F$, put
\[
h=\max_{F\in\F}v(F),\qquad
q=\#\{\,\text{isomorphism types of components of members of }\F\,\}.
\]

\subsection{Component types and the cost of replacement}

\begin{definition}\label{def:rho}
Let $\fq(\F)$ consist of all sets $\C$ of component types occurring in $\F$ such that every $F\in\F$ has at least one component of a type in $\C$. With $z_{\C}(0)=0$, set
\begin{equation}\label{eq:rho}
\rho_{\F}(n)=\max_{\C\in\fq(\F)}\ \max_{0\le m\le n}
\left(\tfrac12 z_{\C}(2m)-z_{\C}(m)\right).
\end{equation}
\end{definition}

For each $\C\in\fq(\F)$, a $\C$-free graph is $\F$-free, so
\begin{equation}\label{eq:zC-le-zF}
z_{\C}(m)\le z_{\F}(m).
\end{equation}

\begin{lemma}\label{lem:rho}
If $z_{\F}(n)=O_{\F}(n)$, then $\rho_{\F}(n)=o_{\F}(n)$.
\end{lemma}

\begin{proof}
Fix $\C\in\fq(\F)$. Since its members are connected, the disjoint union of two $\C$-free bipartite graphs is again $\C$-free. Thus $z_{\C}$ is superadditive. By Fekete's lemma and~\eqref{eq:zC-le-zF}, $z_{\C}(m)/m$ converges to a finite limit. Consequently
\[
a_{\C}(m):=\tfrac12 z_{\C}(2m)-z_{\C}(m)=o(m).
\]
Given $\varepsilon>0$, finiteness of $\fq(\F)$ gives an $m_0=m_0(\F,\varepsilon)\ge1$ such that $a_{\C}(m)\le\varepsilon m$ for every $\C\in\fq(\F)$ and every $m\ge m_0$. The maximum $M_{\F,\varepsilon}$ over the remaining pairs $(\C,m)$ is finite. Hence $0\le\rho_{\F}(n)\le\max\{M_{\F,\varepsilon},\varepsilon n\}$, as required.
\end{proof}

\begin{lemma}[Finite-order bound]\label{lem:finite}
Suppose the members of $\F$ have no isolated vertices. For every $n\ge1$ and every odd $g\ge\max\{3,h\}$,
\begin{equation}\label{eq:finite}
0\le\Delta_{\F}(n,g)\le
\frac{4qh^2}{g+1}\,z_{\F}(n)+\rho_{\F}(n).
\end{equation}
\end{lemma}

\begin{proof}
Let $G$ be an $n$-vertex graph avoiding $\F\cup\Og$. Call a component type \emph{rare} if $G$ does not contain $h+1$ pairwise vertex-disjoint copies of it, and let $\C$ be the set of rare types. If every component type of some $F\in\F$ had $h+1$ disjoint copies, we could embed the components of $F$ in succession. At most $h-1$ vertices are occupied at each step, so one of the candidate copies avoids them all. This works also when a type occurs more than once in $F$. Thus $\C\in\fq(\F)$. For each $H\in\C$, take an inclusion-maximal collection of vertex-disjoint copies of $H$. Their vertex sets, over all these collections, have union $X$ meeting every copy of every rare type. Moreover,
\begin{equation}\label{eq:X-size}
|X|\le qh^2.
\end{equation}

Starting from $G$, extract balls as long as the current graph $J$ meets $X$. Choose $x\in X\cap V(J)$ and let $B_i$ be the closed ball of radius $i$ about $x$ in $J$. For $0\le i\le(g-1)/2$, the induced graph $J[B_i]$ is bipartite by parity of distance from $x$. Indeed, an edge within a distance layer $t\le i$, together with shortest paths to $x$ from its endpoints, would yield a closed odd walk of length $2t+1\le g$ and hence an odd cycle of length at most $g$. The edges leaving $B_i$ run from layer $i$ to layer $i+1$, so the edge boundaries for different radii are disjoint. Select a ball with minimum boundary, delete the boundary edges, and set the ball aside with all its internal edges. This costs at most $2e(J)/(g+1)$ edges. Each round removes a vertex of $X$ from the current graph, so there are at most $|X|$ rounds. A random bipartition keeps half of the edges of $G$ in expectation, giving $e(G)\le2z_{\F}(n)$. Thus the number of edges deleted over all rounds is at most
\begin{equation}\label{eq:cut}
\frac{2|X|}{g+1}\,e(G)\le\frac{4qh^2}{g+1}\,z_{\F}(n).
\end{equation}

The remaining graph $R$ is disjoint from $X$ and hence $\C$-free. Write $m=v(R)$. Its bipartite double cover $\widetilde R=R\times K_2$ is also $\C$-free. To see this, suppose a copy of some $H\in\C$ lies in the cover. If projection to $R$ is injective on this copy, its image is a copy of $H$ in $R$. Otherwise the copy contains both lifts of some vertex of $R$. Since $H$ is connected, a path of length at most $v(H)-1$ in the copy joins them. The two lifts lie on opposite sides of the cover, so the path projects to an odd closed walk of length at most $h-1\le g$, again a contradiction. We conclude that $2e(R)\le z_{\C}(2m)$. Replace $R$ by an extremal $\C$-free bipartite graph $R'$ on $m$ vertices, taking the empty graph if $m=0$. The loss is at most
\[
e(R)-e(R')\le\tfrac12 z_{\C}(2m)-z_{\C}(m)\le\rho_{\F}(n).
\]

Let $G^*$ be the disjoint union of $R'$ and all the balls set aside. This is a bipartite graph on $n$ vertices. In any putative copy of $F\in\F$ in $G^*$, each connected component lies entirely in one ball or entirely in $R'$. Keep the images of the components in the balls as subgraphs of $G$. Each component in $R'$ has a type outside $\C$, so $G$ has $h+1$ vertex-disjoint copies of that type. Embed these components back into $G$ one at a time, avoiding the at most $h-1$ vertices already occupied. This would embed $F$ in $G$. Hence $e(G^*)\le z_{\F}(n)$. Adding the cost in~\eqref{eq:cut} and the cost of replacing $R$ gives
\[
e(G)\le z_{\F}(n)+\frac{4qh^2}{g+1}z_{\F}(n)+\rho_{\F}(n).
\]
Maximizing over $G$ proves the upper bound. The lower bound follows from bipartiteness.
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:A} and Corollary~\ref{cor:ratio}}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $g_0$ be the least odd integer at least $\max\{3,h\}$, and put $L_{\F}=\limsup_{n\to\infty}z_{\F}(n)/n$. For each fixed odd $g\ge g_0$, divide~\eqref{eq:finite} by $n$ and take the upper limit in $n$. Lemma~\ref{lem:rho} gives
\[
D_{\F}(g)\le\frac{4qh^2L_{\F}}{g+1}.
\]
For odd $3\le g<g_0$, the random bipartition bound $\ex(n,\F)\le2z_{\F}(n)$ gives $D_{\F}(g)\le L_{\F}$. Thus $C_{\F}=\max\{4qh^2,g_0\}L_{\F}$ works for every odd $g\ge3$. Deleting isolated vertices from the forbidden graphs changes only finitely many host orders, so the bound holds for the original family as well.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ratio}]
If $g(n)$ is an odd sequence tending to infinity, then $g(n)\ge g_0$ for all sufficiently large $n$. By~\eqref{eq:finite},
\[
0\le\frac{\Delta_{\F}(n,g(n))}{z_{\F}(n)}
\le\frac{4qh^2}{g(n)+1}+\frac{\rho_{\F}(n)}{z_{\F}(n)}.
\]
The first term tends to zero since $g(n)\to\infty$. The second is independent of $g(n)$ and tends to zero by Lemma~\ref{lem:rho} and $z_{\F}(n)=\Theta(n)$.
\end{proof}

\section{A finite lower bound for the Wang--Zhao family}\label{sec:optimal}

\subsection{Chains and the bipartite extremal number}

Fix $\W=\{A_4,A_6,D,S\sqcup T\}$. We recall the chain construction
of Wang and Zhao~\cite{WZ}. Put $Q=K_{4,4}-ab$, where $ab$ is the
deleted edge. The distance between $a$ and $b$ in $Q$ is three.
Form a chain of $k\ge1$ copies of $Q$ by adding the edges
$b_i a_{i+1}$ for $1\le i<k$. Take $t\ge1$ disjoint chains and join
a new vertex $h$ to the ends $a_1,b_k$ of each chain. Denote the resulting
graph by $G_{k,t}$ (Figure~\ref{fig:chain}).
Each chain has $8k$ vertices and contributes $15k+(k-1)+2$ edges, so
\begin{equation}\label{eq:chain-count}
v(G_{k,t})=8kt+1,\qquad e(G_{k,t})=(16k+1)t .
\end{equation}
The vertex $h$ has degree $2t$, and every other vertex has degree four.
Let $G_{k,0}$ consist of the single vertex $h$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,ge]
\begin{scope}[shift={(-1.3,0)}]
  \foreach \i in {0,...,3} {
    \coordinate (l\i) at (0,{0.46*(1.5-\i)});
    \coordinate (r\i) at (1.5,{0.46*(1.5-\i)});
  }
  \foreach \i in {0,...,3} {\foreach \j in {0,...,3} {
    \ifnum\numexpr\i+\j\relax>0
      \draw[black!55,line width=.35pt] (l\i)--(r\j);
    \fi}}
  \foreach \i in {0,...,3} {\node[vtx] at (l\i) {};\node[vtx] at (r\i) {};}
  \node[lab,above] at (l0) {$a$};
  \node[lab,above] at (r0) {$b$};
  \node[lab] at (0.75,-1.05) {$Q=K_{4,4}-ab$};
\end{scope}
\begin{scope}[shift={(1.7,0)}]
  \foreach \i in {1,2,3} {
    \coordinate (a\i) at ({2.2*(\i-1)},-0.25);
    \coordinate (b\i) at ({2.2*(\i-1)+1.35},-0.25);
    \draw[rounded corners=2pt,black!50] ({2.2*(\i-1)},-0.55) rectangle ({2.2*(\i-1)+1.35},0.05);
    \node[lab] at ({2.2*(\i-1)+0.675},-0.25) {$Q_{\i}$};
    \node[vtx] at (a\i) {};
    \node[vtx] at (b\i) {};
    \node[lab,below] at (a\i) {$a_{\i}$};
    \node[lab,below] at (b\i) {$b_{\i}$};
  }
  \draw (b1)--(a2);
  \draw (b2)--(a3);
  \node[vtx] (hh) at (2.875,0.95) {};
  \node[lab,above] at (hh) {$h$};
  \draw (hh) to[out=175,in=60] (a1);
  \draw (hh) to[out=5,in=120] (b3);
\end{scope}
\end{tikzpicture}
\caption{The graph $Q=K_{4,4}-ab$ (left) and one chain attached to $h$ when $k=3$ (right). Each rectangle represents a copy of $Q$. Drawn from the construction in \cite[Figure 2]{WZ}.}
\label{fig:chain}
\end{figure}

\begin{lemma}[Wang and Zhao {\cite[Lemma 2.1 and its proof]{WZ}}]\label{lem:wz}
For $k,t\ge1$, the graph $G_{k,t}$ has odd girth $4k+1$ and is $\W$-free.
Every copy of $T$ in $G_{k,t}$ has centre $h$, so $G_{k,t}-h$ is $T$-free.
\end{lemma}

\begin{lemma}[Wang and Zhao {\cite[Theorem 1.2 and its proof]{WZ}}]\label{lem:zw}
For every $n\ge1$, we have $z_{\W}(n)\le2n+80$. For $n\ge8$, we also have
$z_{\W}(n)\ge4\lfloor n/2\rfloor\ge2n-2$.
\end{lemma}

The constant in the upper bound comes from the three cases of the original
proof. After vertices of current degree at most two have been removed, the
remaining graph $H$ satisfies one of the bounds $e(H)\le2v(H)$,
$e(H)\le2v(H)+80$, or $e(H)\le2(v(H)-1)$. Restoring the vertices adds
at most $2(n-v(H))$ edges. For the lower bound, take two classes of size
$m=\lfloor n/2\rfloor\ge4$, each indexed by $\mathbb Z/m\mathbb Z$.
Join $i$ in the first class to $i,i+1,i+2,i+3$ in the second and add
an isolated vertex if needed. The maximum degree is four, whereas every
member of $\W$ contains a vertex of degree five.

\subsection{Filling the remainder}

For $0\le b\le7$, write $B_b=K_{\lfloor b/2\rfloor,\lceil b/2\rceil}$,
with $B_0$ the empty graph. Both $K_{4,4}$ and every $B_b$ avoid
$A_4,A_6,D,S,T$. The first four graphs have a vertex of degree five,
and $T$ has sixteen vertices. Put
\begin{equation}\label{eq:residue-deficit}
d_b=2b-\lfloor b^2/4\rfloor,\qquad
(d_0,\ldots,d_7)=(0,2,3,4,4,4,3,2).
\end{equation}

\begin{lemma}\label{lem:lower}
Let $n\ge1$ and let $g\ge3$ be odd. Write
\[
k=\left\lceil\frac g4\right\rceil,\qquad
t=\left\lfloor\frac{n-1}{8k}\right\rfloor,\qquad
s=n-1-8kt=8a+b,\quad 0\le b\le7 .
\]
There is an $n$-vertex $(\W\cup\Og)$-free graph $G$ with
\begin{equation}\label{eq:lower-count}
e(G)=2n-2+t-d_b\ \ge\ 2n+\frac{n}{8k}-7 .
\end{equation}
\end{lemma}

\begin{proof}
Take the disjoint union of $G_{k,t}$, $a$ copies of $K_{4,4}$ and one copy
of $B_b$. For $t\ge1$, the chain graph is $\W$-free and has odd girth
$4k+1>g$. For $t=0$, it consists of a single vertex. The added graphs are
bipartite and avoid every component of every member of $\W$. Hence any
copy of a member of $\W$ would lie entirely in $G_{k,t}$, and the union
avoids $\W\cup\Og$. By \eqref{eq:chain-count} and $n=8kt+1+8a+b$,
\[
e(G)=(16k+1)t+16a+\lfloor b^2/4\rfloor=2n-2+t-d_b .
\]
Since $n\le 8k(t+1)$, we have $t\ge n/(8k)-1$.
Now use $d_b\le4$ from \eqref{eq:residue-deficit}.
\end{proof}

\begin{corollary}\label{cor:lower}
For all $n\ge1$ and all odd $g\ge3$,
\[
\Delta_{\W}(n,g)\ge\frac{n}{8\lceil g/4\rceil}-87 .
\]
\end{corollary}

\begin{proof}
Subtract the upper bound in Lemma~\ref{lem:zw} from the edge count in
Lemma~\ref{lem:lower}.
\end{proof}

\subsection{The exact replacement cost}

\begin{lemma}\label{lem:replace}
For every $\C\in\fq(\W)$ and every $m\ge0$,
\[
2m-d_{m\bmod8}\le z_{\C}(m)\le2m .
\]
Consequently, $\rho_{\W}(n)\le4$ for every $n$, with equality for every
$n\ge4$.
\end{lemma}

\begin{proof}
Write $m=8a+b$ with $0\le b\le7$. The disjoint union of $a$ copies of
$K_{4,4}$ and one $B_b$ avoids every component type of $\W$, so it is
$\C$-free and has $16a+\lfloor b^2/4\rfloor=2m-d_b$ edges.
For the upper bound, $z_{\C}(u)\le z_{\W}(u)\le2u+80$ for all $u$.
If $z_{\C}(m)>2m$ for some $m$, then $r$ disjoint copies of an extremal
graph of order $m$ give $z_{\C}(rm)\ge r z_{\C}(m)>2rm+80$ for
sufficiently large $r$, since every member of $\C$ is connected.
This contradiction gives $\tfrac12 z_{\C}(2m)-z_{\C}(m)\le d_b\le4$.
For the reverse inequality, $K_{2,2}$ and $K_{4,4}$ are $\C$-free and
attain the maximum number of edges in a bipartite graph on four and eight
vertices, respectively. Thus $\tfrac12 z_{\C}(8)-z_{\C}(4)=
\tfrac12\cdot16-4=4$. For $n\ge4$ we may take $m=4$ in the definition of
$\rho_{\W}(n)$.
\end{proof}

\section{The upper bound for the Wang--Zhao family}

We adapt the component argument of Wang and Zhao
\cite[Lemma 3.1 and the proof of Theorem 1.2]{WZ} to graphs of odd girth at least nine.
We first establish the local properties needed for this argument.

\begin{lemma}\label{lem:local-hub}
Let $H$ have minimum degree at least three and contain no member of
$\{A_4,A_6,D\}\cup\mathcal O_7$. Fix a vertex $h$ of degree at least five, and put
$R=H-h$ and $M=N_H(h)$.
\begin{enumerate}
\item For every $m\in M$, some five-edge path starting at $h$ has first edge $hm$.
Any two distinct vertices of $M$ in the same component of $R$ have distance at least six in $R$.
\item If $R$ is $T$-free, then each component of $R$ contains at most two vertices of $M$.
\end{enumerate}
\end{lemma}

\begin{proof}
The last vertex of a path of length at most four has at most two neighbours on the path.
An edge back to a vertex two or four steps earlier would close a triangle or a five-cycle.
The minimum degree condition therefore allows us to extend $hm$, one edge at a time,
to a five-edge path. After its first vertex, the path stays in the component of $R$ containing $m$.

No four- or six-cycle passes through $h$. Otherwise choose a shortest such cycle.
A chord from $h$ on a four-cycle would create a triangle. On a six-cycle it would
create a triangle or a shorter four-cycle through $h$. Thus $h$ has precisely two
neighbours on the chosen cycle. Three of its neighbours outside the cycle complete
a copy of $A_4$ or $A_6$. If a path in $R$ of length at most five joined two distinct
vertices of $M$, the two edges to $h$ would close a cycle of length between three
and seven. Its odd lengths are forbidden, and its even lengths have just been excluded.
This proves the first part.

Suppose now that $R$ is $T$-free. Two five-edge paths in $R$ starting at $m\in M$
cannot meet only at $m$. Their union would be a ten-edge path with midpoint $m$,
and the distance bound ensures that the path contains no other vertex of $M$.
The edge $mh$ and four edges from $h$ to other members of $M$ would then give $D$.
In particular, no simple path in $R$ visits three vertices of $M$,
since we could take five edges on each side of the middle one.

Assume that a component of $R$ contains distinct $m_1,m_2,m_3\in M$,
and let $Y$ be a tree with the fewest edges containing all three.
Every leaf of $Y$ belongs to $\{m_1,m_2,m_3\}$. Since $Y$ cannot be a path,
all three are leaves, and $Y$ has a unique vertex $x$ of degree three.
Let $P_i$ be the $x$--$m_i$ path in $Y$, of length $r_i$.
The distance bound gives $r_i+r_j\ge6$ whenever $i\ne j$.

For $r_i<5$, extend $P_i$ from $m_i$ until it has length five,
at first requiring only that each individual path remain simple.
For the first step, $d_R(m_i)\ge2$ and only the predecessor of $m_i$ on $P_i$
is adjacent to $m_i$ along or across that path. An edge to an earlier vertex
would give a shorter arm and a smaller tree containing the three specified vertices.
At any later step, the current endpoint is distinct from $m_i$ and at distance at most
$4-r_i\le3$ from it. Thus the endpoint is outside $M$, has degree at least three
in $R$, and has at most two neighbours on the current path, as in the first paragraph.
Write $E_i$ for the added segment, of length $5-r_i$.

The resulting paths still meet only at $x$. Indeed, suppose that $u\in P_j$ is
the first point where an extension $E_i$, traversed from $m_i$, meets another
original arm. Then $u\ne x$. For the third index $k$, follow $P_k$ from $m_k$ to $x$,
then $P_i$ to $m_i$, then $E_i$ to $u$, and finally $P_j$ to $m_j$.
This is a simple path visiting three vertices of $M$, a contradiction.
Nor can two added segments $E_i,E_j$ intersect. An intersection would give a walk
from $m_i$ to $m_j$ of length at most $(5-r_i)+(5-r_j)\le4$.
Truncating each longer original arm to its first five edges from $x$ now gives $T$ in $R$.
\end{proof}

\begin{lemma}\label{lem:surplus-piece}
Let $g\ge7$ be odd and let $J$ be a connected $\mathcal O_g$-free graph.
If one vertex $h$ has degree two and every other vertex has degree four, then
\[
v(J)-1\ \ge\ 2(g+1).
\]
\end{lemma}

\begin{proof}
In a bipartition of $J$, the degree sum on the side of $h$ would be $2$ modulo $4$,
and the sum on the other side would be $0$ modulo $4$. Both would have to equal $e(J)$.
Thus $J$ has an odd cycle. Take a shortest one, $P$, of length $\ell\ge g+2$.
It has no chord, since a chord would split it into two shorter cycles, one of odd length.

If a vertex outside $P$ is adjacent to two vertices of $P$, they divide $P$
into an odd arc and an even arc. The odd arc and the two edges to the outside
vertex give an odd cycle of length at least $\ell$, so the even arc has length two.
Once one neighbour on $P$ is fixed, the only other candidates are the vertices two steps
away in the two directions. For $\ell\ge9$, no two-edge arc joins those two candidates.
Hence every vertex outside $P$ has at most two neighbours on $P$.
At least $\ell-1$ vertices on $P$ have degree four. Each sends two edges outside $P$,
so $J$ has at least $\ell-1$ vertices outside $P$. It follows that
$v(J)-1\ge2\ell-2\ge2(g+1)$.
\end{proof}

\begin{lemma}\label{lem:sharp-upper}
For every odd $g\ge7$ and every $n\ge1$,
\[
\Delta_{\W}(n,g)\ \le\
\max\left\{82,\frac{n-1}{2(g+1)}\right\}.
\]
\end{lemma}

\begin{proof}
Let $G$ be an $n$-vertex graph avoiding $\W\cup\Og$. Repeatedly delete a vertex of
current degree at most two, and write $H$ for the remaining graph and $N=v(H)$.
Then
\[
e(G)\ \le\ 2(n-N)+e(H).
\]
If $H$ is empty, $e(G)\le2n$. Otherwise $H$ has minimum degree at least three.

First suppose that $H$ has maximum degree at most seven.
If $H$ contains $T$, deleting its sixteen vertices removes at most $112$ edges.
The remaining graph is $S$-free since $H$ avoids $S\sqcup T$.
Consequently $e(H)\le112+2(N-16)=2N+80$.
If $H$ is $T$-free, its maximum degree is at most four.
Indeed, if $d_H(h)\ge5$, Lemma~\ref{lem:local-hub} gives at least three components
of $H-h$ containing neighbours of $h$. Five-edge paths from $h$ into three of these
components meet only at $h$ and would give $T$. Thus $e(H)\le2N$ in this case.

Now suppose that some vertex $h$ has degree at least eight, and write
$R=H-h$ and $M=N_H(h)$. By the first part of Lemma~\ref{lem:local-hub},
a five-edge path in $R$ contains at most one vertex of $M$.
A copy of $T$ in $R$ would therefore meet $M$ in at most three vertices.
Then $h$ and five of its remaining neighbours would give a disjoint $S$.
Hence $R$ is $T$-free. By the second part of Lemma~\ref{lem:local-hub}, each
component of $R$ contains at most two vertices of $M$, and at least four components meet $M$.

Every vertex $v\in V(R)$ satisfies $d_H(v)\le4$. To see this, if a component of
$R$ contains $S$, at least three other components meet $M$. Five-edge paths from $h$
into those three components give a disjoint $T$. Thus $R$ has maximum degree at most four.
If $m\in M$ has degree four in $R$, take five-edge paths from $h$ into two other
components meeting $M$. Together they form a ten-edge path with midpoint $h$.
The edge $hm$ and the four edges from $m$ to its neighbours in $R$ now complete $D$.
It follows that vertices of $M$ also have degree at most four in $H$.

For a component $C$ of $R$, put $s=|M\cap V(C)|\le2$. Summing degrees over $V(C)$ gives
\[
2e(C)+s\le4v(C),\qquad e(C)+s-2v(C)\le s/2.
\]
The integer $e(C)+s-2v(C)$ can be positive only if it equals one, $s=2$,
and every vertex of $C$ has degree four in $H$. In that case $J=H[V(C)\cup\{h\}]$
has degree two at $h$ and degree four elsewhere.
By Lemma~\ref{lem:surplus-piece}, each component contributing an extra edge
uses at least $2(g+1)$ vertices. Since the components are disjoint,
\[
e(H)=\sum_C\bigl(e(C)+|M\cap V(C)|\bigr)
    \le 2(N-1)+\frac{N-1}{2(g+1)}.
\]
Restoring the deleted vertices and combining the two cases yields
\[
e(G)\le\max\left\{2n+80,\ 2n-2+\frac{n-1}{2(g+1)}\right\}.
\]

For $n\ge8$, Lemma~\ref{lem:zw} gives $z_{\W}(n)\ge4\lfloor n/2\rfloor\ge2n-2$.
Subtracting gives the asserted bound. For $n\le7$, every odd cycle would have length at most
$g$, so every admissible graph is bipartite and $\Delta_{\W}(n,g)=0$.
\end{proof}

For fixed odd $g\ge7$, Lemma~\ref{lem:sharp-upper} and Corollary~\ref{cor:lower} give
\begin{equation}\label{eq:sharp-sandwich}
\frac{1}{8\lceil g/4\rceil}\ \le\ D_{\W}(g)\ \le\ \frac{1}{2(g+1)} .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:B} and Corollary~\ref{cor:optimal}]
Combine Corollary~\ref{cor:lower} and Lemma~\ref{lem:sharp-upper}. For odd $g$ the lower denominator $8\lceil g/4\rceil$ equals $2(g+1)$ or $2(g+3)$ according as $g\equiv3$ or $1\pmod4$. Both reciprocals differ from $1/(2g)$ by $O(g^{-2})$. The upper bound is at most $n/[2(g+1)]+82$. These estimates yield the uniform error term and, upon division by $n/(2g)$, the claimed asymptotic for $g\to\infty$ with $g=o(n)$. The bounds in \eqref{eq:sharp-sandwich} give the stated limit. When $g\equiv3\pmod4$ the two finite-order slopes coincide, proving the additive $O(1)$ assertion.
\end{proof}
For completeness, if $g=3$ or $5$, a random bipartition gives
$\Delta_{\W}(n,g)\le z_{\W}(n)\le2n+80$. Together with the uniform lower bound, this also gives $\Delta_{\W}(n,g)=\Theta(n/g)$ along every odd sequence $3\le g=o(n)$, whether or not $g$ tends to infinity.

\section{Further questions}
For a fixed cutoff $g\equiv1\pmod4$, $g\ge9$, our bounds leave the interval
\[
\frac{1}{2(g+3)}\le D_{\W}(g)\le\frac{1}{2(g+1)}.
\]
A more precise description of components contributing one extra edge might decide whether the chain construction has the optimal slope for these cutoffs.

For a general finite family with $z_{\F}(n)=\Theta(n)$, is $\rho_{\F}(n)$ bounded? An affirmative answer would yield $\Delta_{\F}(n,g)=O_{\F}(n/g+1)$ uniformly. When every member is connected, one may take the whole graph as the remainder in the double-cover argument, recovering the bound $\Delta_{\F}(n,g)\le z_{\F}(2n)/2-z_{\F}(n)$ for sufficiently large fixed $g$ \cite[Proposition 1.3]{WZ}. Exact equality can fail by parity: for $\F=\{K_{1,3}\}$ and odd $n>g$, the cycle $C_n$ attains $n$ edges, whereas the bipartite optimum is $n-1$, attained by $P_n$. Here a bipartite graph of maximum degree two with $n$ edges would be a union of even cycles.

\section*{Code availability}
Verification software and reference outputs for the finite examples in this paper have been assigned Zenodo DOI \href{https://doi.org/10.5281/zenodo.24856918}{10.5281/zenodo.24856918} (version 1.0.0).

\section*{AI assistance}
OpenAI's ChatGPT (Codex) assisted with developing the sharp upper bound for the Wang--Zhao family, checking the mathematical arguments, writing and testing the finite verification programs, and preparing the English and Chinese manuscripts. The author has checked and understood all parts of the contribution.

\end{document}